\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\sha}[1]{\allowbreak\texttt{\footnotesize #1}\allowbreak}
\author{Greg D. Partin\\Emergent Physics Lab\\
\small \href{https://orcid.org/0009-0004-0327-6528}{ORCID 0009-0004-0327-6528}}
\date{January 4, 2027 --- Version 1.0}
\title{Finite-box Cheeger and spring-energy bounds for the C19 lattice\\
\large Exact weighted cuts, periodic geometry and a Lean-verified spectral comparison}
\begin{document}\maketitle
\begin{abstract}
We specialize the existing weighted-graph Cheeger inequality to the stationary real $\chi$ spring of the unchanged C19 action on finite periodic three-dimensional boxes. The action weights are two on the six face bonds and one on the twelve edge bonds; the weighted degree is exactly 24, including coincident periodic neighbor destinations. On a box of side $L\ge2$, translation-averaged indicator disagreement and paths along native face steps establish $\min(|S|,|S^c|)\le L\,C(S)$ for every region $S$, where $C(S)$ is its outgoing directed native cut. Thus conductance is at least $1/(24L)$ and the normalized gap is at least $(1/(24L))^2/2$. With the exact action-derived normalization, the ordered-bond spring energy of every nonzero real mean-zero field is at least its squared norm divided by $24L^2$. A proper positive-width axial slab has exact cut $12L^2$; the separate proved conservative slab witness gives conductance at most $2/k$ for width $1\le k\le L/2$. These estimates establish inverse-side conductance scaling, not a matching spectral upper rate. The Lean 4 derivation reuses Tau Ceti's generic weighted Cheeger theorem and the accepted native Green bridge; it was accepted in LeanPool PR 1883. No new action, continuum physical scale, full nonlinear dynamics, physical gravity law or experimental prediction is claimed.
\end{abstract}

\section{Native stationary spring and the weighted graph}
Cheeger inequalities connect the difficulty of separating a weighted graph to a lower bound on its normalized spectral gap \cite{chung,tauceti}. The mathematical question in this work is how the actual finite periodic geometry of a specified action constrains its stationary real $\chi$ spring. We do not derive a new general graph inequality. We prove the native weight and geometry identities needed to use the already established inequality, and keep the distinction between a graph normalization and the native ordered-bond energy.

The starting point is the pinned V3.7/v40.5 C19 action and its real spring component, not a separately postulated adjacency. Each site has eighteen directed neighbor indices: six face offsets of weight two and twelve edge offsets of weight one. The center is the reference site for differences, not a nineteenth nonzero bond. Let $V_L=(\Z/L\Z)^3$ with integer $L\ge2$ and periodic addition; thus $N=|V_L|=L^3$. For each native directed index $n$ let $d_n$ denote the offset and $w_n$ its action weight. The weighted adjacency is the existing native matrix of the Green proof \cite{core,green},
\begin{equation}
 W_{ij}=\sum_n w_n\,\mathbf{1}_{\{j=i+d_n\}},\qquad i,j\in V_L . \label{eq:weight}
\end{equation}
If distinct directed indices reach the same periodic destination, their weights add in $W_{ij}$; we do not deduplicate them. This matters even at side $L=2$. Reversing each native bond proves symmetry of $W$, and each summand is nonnegative. Summing the row gives the exact weighted degree
\begin{equation}
 d_i=\sum_jW_{ij}=6\cdot2+12\cdot1=24.
\end{equation}
With $D$ the diagonal degree matrix, the usual weighted graph Laplacian is $\mathcal L=D-W$. The actual action-derived restoring spring, denoted $\operatorname{spring}(u)$ in Lean, satisfies
\begin{equation}
 \operatorname{spring}(u)_i=-2(\mathcal L u)_i .\label{eq:spring}
\end{equation}
This identity is imported from the pinned native Green formalization, which compares the action-defined spring to the existing weighted Laplacian rather than inventing a separate force. In particular this is the stationary spatial spring component of the field equations, not a statement about their full nonlinear acceleration or time evolution.

Define the nonnegative ordered-bond energy for a real field $u:V_L\to\R$ by
\begin{align}
 \mathcal E(u)&=\sum_{i,j\in V_L}W_{ij}(u_i-u_j)^2\\
 &=-\sum_{i\in V_L}u_i\operatorname{spring}(u)_i
 =2u^\mathsf{T}\mathcal L u . \label{eq:energy}
\end{align}
Both bond orientations contribute to the double sum; the factor of two in (\ref{eq:energy}) is essential. This quadratic form is the precise energy convention used here, not the entire physical Hamiltonian or its potential terms.

\section{Directed cuts and normalized conductance}
For a subset $S\subseteq V_L$, write $S^c=V_L\setminus S$. Its native directed outgoing cut is
\begin{equation}
 C(S)=\sum_{i\in S}\sum_n w_n\,\mathbf{1}_{\{i+d_n\notin S\}} . \label{eq:cut}
\end{equation}
By collecting native weights at destinations in (\ref{eq:weight}), the proof identifies $C(S)=\sum_{i\in S,j\in S^c}W_{ij}$, the actual cut of the weighted graph. Symmetry gives $C(S)=C(S^c)$. A self-loop contributes zero to the outgoing cut. The native volume of $S$ is $\operatorname{vol}(S)=\sum_{i\in S}d_i=24|S|$. Thus for every nonempty proper region,
\begin{equation}
 \Phi(S)=\frac{C(S)}{24\min(|S|,|S^c|)},\qquad
 h=\min_{\varnothing\ne S\subsetneq V_L}\Phi(S). \label{eq:conductance}
\end{equation}
These are the definitions of graph set conductance and the Cheeger constant specialized by the native degree and cut identities. No continuum volume or surface scale enters the normalization.

\section{A translation-averaged native isoperimetric estimate}
The finite geometric work is to lower-bound the cut of \emph{every} region, not merely calculate one example. For $f:V_L\to\R$ and displacement $y\in V_L$, define its total translation disagreement
\begin{equation}
 T_f(y)=\sum_{i\in V_L}|f(i+y)-f(i)|.
\end{equation}
Exact translation-invariance of the finite sum and the absolute-value triangle inequality give
\begin{equation}
 T_f(y+z)\le T_f(y)+T_f(z),\qquad T_f(ny)\le nT_f(y),\quad n\in\mathbb N.
\end{equation}
Here $ny$ is repeated addition in the periodic group. Let $e_1,e_2,e_3$ be the three positive coordinate faces of the native stencil. Each displacement has its canonical residues $r_j\in\{0,\ldots,L-1\}$, so $y=\sum_{j=1}^3r_je_j$. Applying the preceding inequalities and $r_j<L$ yields the conservative bound
\begin{equation}
 T_f(y)\le L\big[T_f(e_1)+T_f(e_2)+T_f(e_3)\big]. \label{eq:path}
\end{equation}
This uses actual native face paths and neither assumes an isoperimetric inequality on a continuum cube nor replaces the weighted geometry by a fitted metric.

Now set $f=\mathbf 1_S$ and let $a=|S|$, $b=|S^c|$, so $a+b=N$. For each fixed starting site, translation through every $y$ scans every site exactly once. The number of disagreements is $b$ if the starting site belongs to $S$, and $a$ otherwise. Summing over all starting sites gives an exact separated-pair identity,
\begin{equation}
 \sum_{y\in V_L}T_f(y)=2ab . \label{eq:pairs}
\end{equation}
Both orientations of a separated pair are counted. This is a universal finite identity for arbitrary $S$; it is not inferred from a sampled region.

For a positive face step $e_j$, the sum $T_f(e_j)$ counts outgoing disagreements and incoming disagreements. The two numbers are equal because translation by $e_j$ preserves $|S|$. Thus $T_f(e_j)$ is twice the number of outgoing positive face steps. The selected positive native face has weight two, so its contribution to the outgoing cut is exactly $T_f(e_j)$. The three positive face indices are distinct, even when their periodic destinations coincide with other neighbor indices. The remaining native bond weights are nonnegative. Hence
\begin{equation}
 T_f(e_1)+T_f(e_2)+T_f(e_3)\le C(S). \label{eq:faces}
\end{equation}
Combining (\ref{eq:path}), (\ref{eq:pairs}) and (\ref{eq:faces}) gives $2ab\le NL\,C(S)$. Since $N=a+b$ and $\min(a,b)N\le2ab$, division by positive $N=L^3$ proves
\begin{equation}
 \boxed{\min(|S|,|S^c|)\le L\,C(S)}. \label{eq:iso}
\end{equation}
This lower bound remains true for the empty or full set (both have zero smaller-side size); the conductance ratio uses only proper nonempty sets. Applying (\ref{eq:iso}) to the denominator in (\ref{eq:conductance}) gives the explicit native bound
\begin{equation}
 \boxed{h\ge\frac{1}{24L}} . \label{eq:hbound}
\end{equation}
The constant is conservative: the proof uses only the three selected positive faces for the cut lower bound. It does not assert that a slab minimizes the Cheeger constant or that the numerical lower coefficient is optimal.

\section{The native normalized gap and mean-zero energy}
We use Tau Ceti's existing weighted-graph theorem at its pinned revision \cite{tauceti}, which for symmetric nonnegative weights proves
\begin{equation}
 \frac{h^2}{2}\le\lambda_2\le2h,
 \qquad 1-\sqrt{1-h^2}\le\lambda_2 . \label{eq:cheeger}
\end{equation}
Here $\lambda_2$ denotes \texttt{TauCeti.WeightedGraph.fiedlerValue}, the infimum of the weighted Rayleigh quotient over nonzero fields of weighted mean zero. The pinned provider uses the Rayleigh definition directly; since all degrees are positive and $L\ge2$, it corresponds to the second smallest eigenvalue of the normalized Laplacian. We use the first lower bound of (\ref{eq:cheeger}), not a new derivation of this general theorem. The provider also credits Braams's earlier lean-ASGT formalization; the graph theory itself is established mathematics.

In the native regular graph the weighted mean-zero condition is $\sum_i d_i u_i=24\sum_i u_i=0$. Thus for any nonzero $u$ with $\sum_i u_i=0$,
\begin{equation}
 \lambda_2\le \frac{u^\mathsf{T}\mathcal L u}{24\sum_i u_i^2} . \label{eq:rayleigh}
\end{equation}
The Lean energy theorem explicitly assumes the squared norm is positive, as it is for a nonzero real finite field. The lower bound (\ref{eq:hbound}) and the generic normalized Cheeger result give
\begin{equation}
 \boxed{\lambda_2\ge\frac12\left(\frac{1}{24L}\right)^2 =\frac{1}{1152L^2}}. \label{eq:gap}
\end{equation}
Finally combining (\ref{eq:rayleigh}), (\ref{eq:cheeger}) and the native exact energy identity (\ref{eq:energy}) yields the native Poincar\'e-type bound
\begin{align}
 \mathcal E(u)&\ge 2\,\frac{h^2}{2}\,24\sum_i u_i^2\\
 &\ge 24\left(\frac{1}{24L}\right)^2\sum_i u_i^2
 =\boxed{\frac{1}{24L^2}\sum_i u_i^2}. \label{eq:energybound}
\end{align}
The coefficient in (\ref{eq:energybound}) is in native dimensionless lattice units and differs from (\ref{eq:gap}) because the graph quotient is normalized by degree and the native spring energy counts ordered bonds. The result controls a static quadratic form away from its constant mode; it does not establish a time-decay rate, propagation speed, continuum physical gap or motion of a localized state.

\section{Exact axial slab cut and the conductance witness}
A complementary check is an explicit bounded region whose native cut can be computed rather than estimated. Let $S_k$ be the first $k$ axial layers in the $x$ direction, with $1\le k<L$. A site is in the slab exactly when its first coordinate's residue is less than $k$. Thus $|S_k|=kL^2$, and each of the left and right boundary layers contains exactly $L^2$ sites.

The native bond weights partition by $x$-displacement as follows:
\begin{center}\small
\begin{tabular}{@{}lrr@{}}
\toprule
$x$-offset & Bond classes & Total weight\\
\midrule
$+1$ & one face and four edges & 6\\
$-1$ & one face and four edges & 6\\
$0$ & four faces and four edges & 12\\
\bottomrule
\end{tabular}\end{center}
An offset with zero $x$-component cannot leave the slab. A positive $x$-offset leaves the region precisely at the last layer; a negative $x$-offset leaves precisely at layer zero by the periodic wrap. Therefore the exact outgoing-native bond weight at $i\in S_k$ is
\begin{equation}
 6\mathbf1_{\{x_i=k-1\}}+6\mathbf1_{\{x_i=0\}}.
\end{equation}
Summing the two layer indicators, even if they coincide when $k=1$, proves the exact theorem
\begin{equation}
 \boxed{C(S_k)=12L^2},\qquad L\ge2,\quad 1\le k<L . \label{eq:slab}
\end{equation}
For $L=2,k=1$, the two outward direction classes may land on identical periodic destinations; their weights must both be counted. The proof uses the indexed native bond sum, which gives the same exact formula without an informal distinct-neighbor assumption.

The separately formalized conservative slab bound uses at most 24 units of outgoing weight on each of two boundary layers, hence $C(S_k)\le48L^2$. When $1\le k$ and $2k\le L$, the slab is no larger than its complement, so the accepted supporting theorem proves
\begin{equation}
 h\le\frac{48L^2}{24kL^2}=\frac{2}{k}. \label{eq:upper}
\end{equation}
The exact identity (\ref{eq:slab}) gives a sharper cut itself; the declared conductance upper witness (\ref{eq:upper}) is conservative. Merely substituting the exact cut into the ratio in (\ref{eq:conductance}) would give the sharper arithmetic witness $1/(2k)$, but we do not present that as a separate accepted theorem declaration. Taking $k=\lfloor L/2\rfloor$ in the proved (\ref{eq:upper}) and comparing with (\ref{eq:hbound}) establishes inverse-side conductance scaling up to constants. No matching sharp spectral upper rate or continuum limit is proved.

\section{Formal verification and scope}
The original exact owner source of the accepted port is \href{https://github.com/gpartin/LeanCheegerDerivation/tree/f158bf7d914061cae12b5437f380bab6baa45607}{gpartin/LeanCheegerDerivation}, revision
\begin{center}\sha{f158bf7d914061cae12b5437f380bab6baa45607}.\end{center}
The owner uses Lean 4.37.0, C19Core revision \sha{8a93eee2bf11813d8aabc2bec2dac035f96df7a2}, Green identities \sha{cee7c6b1b44f69ce04d563dd449963820c6b3d7c}, Tau Ceti \sha{8da081f38942c3b2b4930ac863f772106d6ef9d8}, and transitive Mathlib \sha{b19a33db3379b26e9dd8e640ee93c4f0548fca0a}. The \href{https://github.com/gpartin/LeanCheegerDerivation/actions/runs/53551150190}{direct owner proof run 53551150190} passed the complete build (9,007 jobs) and the ten explicit theorem axiom reports, each using only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. This historical owner run also reported nonfatal style suggestions. The separate research red-team enumerated all 256 regions at side two, sampled 3,000 reproducible regions at side three, and enumerated axial slab widths on sides two through five. Those diagnostic finite checks do not substitute for the universal Lean statements.

The \href{https://github.com/LeanPool/lean-pool/pull/1883}{LeanPool PR 1883} merged on January 4, 2027, at
\sha{33daa335c431bd244765051dcaf10e7250669fa9}.
The verified \href{https://github.com/LeanPool/lean-pool/blob/33daa335c431bd244765051dcaf10e7250669fa9/LeanPool/projects/c19-cheeger.yaml}{project card} lists as its main results the normalized-gap lower bound, exact axial slab cut, and mean-zero spring-energy estimate. Its supporting imported proofs give the finite cut and conductance bridge. The two challenge declarations in \texttt{Submission.lean} instantiate the gap and slab endpoints. The accepted source has proof-script improvements and removes some unnecessary local assumptions, without weakening the three main results. The owner source pin above is the provenance of the accepted port.

\begin{quote}\small\raggedright
Selected exact declarations (namespace \texttt{CheegerC19}):

\textbf{Native geometry:} \texttt{native\_degree\_eq\_24}, \texttt{nativeCut\_eq\_cutWeight}, \texttt{native\_set\_conductance\_formula}, \texttt{nativeSpringEnergy\_eq\_neg\_spring}, \texttt{nativeSpringEnergy\_eq\_two\_laplacian}.

\textbf{Finite cut and conductance:} \texttt{periodic\_disagreement\_double\_sum}, \texttt{translationDistance\_le\_faces}, \texttt{face\_translation\_cost\_le\_native\_cut}, \texttt{periodic\_nativeCut\_lower}, \texttt{periodic\_nativeConductance\_lower}.

\textbf{Accepted card main results:} \texttt{periodic\_native\_gap\_lower}, \texttt{periodic\_native\_mean\_zero\_energy\_lower}, \texttt{axialSlab\_nativeCut\_exact}.

\textbf{Slab witness:} \texttt{axialSlab\_card}, \texttt{c19\_positive\_x\_weight\_sum}, \texttt{c19\_negative\_x\_weight\_sum}, \texttt{axialSlab\_nativeCut\_le\_two\_boundary\_degrees}, \texttt{periodic\_nativeConductance\_le\_slab}.
\end{quote}
The hosted owner workflow uses \texttt{lake build LeanCheegerDerivation} and \texttt{lake env lean Audit.lean}. It checks the exact tracked dependency files remain unchanged. The repository's shared local workflow is respected for local verification. Independent downstream acceptance is the LeanPool merge and associated checks, not a substitute for physical validation. The owner code retains MIT licensing; the downstream port carries its Apache 2.0 module headers and original MIT-source provenance.

\section{Conclusion}
The mathematical contribution is an exact native graph comparison and finite periodic-box quantitative geometry: a universal directed-region cut lower bound, a normalized Cheeger gap and ordered-bond mean-zero spring-energy lower bound, plus an exact axial slab cut. All use the unchanged action's native weights. The generic Cheeger theorem and Green identity are reused, not claimed as new discoveries. The proofs neither give a full continuum PDE limit nor prove that the finite geometry has a physical scale, particle content, nonlinear dynamics, gravitational attraction, or an observational consequence. A matching upper spectral-gap rate and physical continuum calibration remain open.

\section*{Acknowledgments and declaration}
This research is human-directed and AI-assisted. AI assistants contributed Lean implementation, refactoring, proof port, verification support and manuscript preparation. The exact formal statements and pinned revisions delimit the mathematical claims. LeanPool acceptance is not experimental validation or journal peer review. No new experimental data are reported. This manuscript is licensed under Creative Commons Attribution-NonCommercial-NoDerivatives 4.0 International (CC BY-NC-ND 4.0); the separate Lean software retains its MIT license.

\end{document}